\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace,booktabs}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\numberwithin{equation}{section}
\DeclareMathOperator{\conv}{conv}
\newcommand{\R}{\mathbb R}
\newcommand{\papertitle}{The sharp local cubic centering gap for symmetric decagons}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{16 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For an origin-symmetric planar decagon, let \(V\) be the vertex index,
\(W\) its restriction to origin-centered enclosing parallelograms, and
\(\delta\) the linear Banach--Mazur distance excess from an affine-regular
hexagon. Conditional on the stated predecessor results, we show that
the centering gap is bounded above by
\(\delta^2/4+((36+35\sqrt2)/48)\delta^3+O(\delta^4)\), uniformly for all
nearby decagons. The coefficient is attained asymptotically by the
orientation-switch family. Two support inequalities control the
transverse split displacement at order \(\delta^2\), even when the
vertices approach the limiting profile at different rates. This
permits an exact normalization at the true distance scale.
\end{abstract}

\PaperAssuranceStatus{The results are provisional. AI reviewers
examined the proof note and the manuscript's final-cycle draft. Exact finite checks cover the metric
inequalities, selected expansions and trial enclosures. The index
conclusions depend on earlier provisional results. Establishing the
claims requires verification of the continuous arguments and their
premises. Qualified human mathematical examination and formal proof
verification are undocumented.}

\section{Setting and result}

For an origin-symmetric planar convex body \(K\) with interior let
\(N_K(p)=\inf\{t>0:p\in tK\}\). Its vertex index \(V(K)\) is the
infimum of \(\sum_i N_K(p_i)\) over finite point sets with
\(K\subset\conv\{p_i\}\) \cite{bl}. Let \(W(K)\) be the same
infimum over origin-centered parallelograms. Define
\[
 \begin{gathered}
 H=\{(x,y): |x|,|y|,|y-x|\le1\},\\
 \delta(K)=\inf\{\rho-1:H\subset LK\subset \rho H,\ \rho\ge1,\
                         L\in{\rm GL}(2,\R)\}.
 \end{gathered}
\]
Here \(H\) is an affine-regular hexagon and the sandwich maps are
linear. Write \(r=\sqrt2,\ T=1+r,\ G=2+r,\ \tau=1/T,\ s_0=2-r\),
\(B=T/2\), and
\[
 c_*=\frac{36+35r}{48},\qquad c_0=\frac{11r+4}{16},
 \qquad k_0=\frac{6r+1}{8}.
\]
\begin{theorem}\label{thm:main}
Under the premises specified below, there are \(C,\delta_0>0\) such
that every origin-symmetric decagon \(K\) with \(0<\delta=\delta(K)<\delta_0\)
satisfies
\begin{equation}\label{eq:main}
 W(K)-V(K)\le \delta^2/4+c_*\delta^3+C\delta^4.
\end{equation}
The limsup of \((W(K)-V(K)-\delta^2/4)/\delta^3\) over these decagons
as \(\delta\downarrow0\) equals \(c_*\).
\end{theorem}

The sharp quadratic bound for decagons gives leading coefficient
\(1/4\) and identifies the limiting split corner \cite{quarter,split}.
For particular construction families, the cubic coefficient reaches
\(c_*\) at an orientation tie \cite{orientation}, and lengthening the
split or allowing bounded coupled second-order shifts does not increase
it \cite{long,coupled}. To handle decagons with arbitrary relative rates,
we first use a near-maximal quadratic gap to control the two vertices
at the split corner. An enclosing support and the actual short side
bound the transverse displacement from opposite directions. The
resulting chart uses \(h=\delta(K)\) exactly. Six necessary metric
inequalities cancel the possible contribution of two order-\(h^2\)
contact displacements. The last step compares the actual unrestricted
minimum with a feasible centered trial in a second orientation. The
appendix treats an explicit intermediate-scale perturbation separately.

\paragraph{Premises.}
The vertex-index conclusions use the following results from the
author's provisional, unrefereed preprints.
\begin{description}
\item[H1.] \(V(H)=W(H)=3+2r\), and genuine enclosing pentagons of \(H\)
have cost at least six \cite[Theorem~1.1 and \S5]{hex}.
The value of \(V(H)\) corrects the hexagon equality assertion in
\cite[abstract and Remark~2 after Theorem~4.1]{bl}.
\item[H2.] Complete classification of the minimizing quadrilaterals
of \(H\), including the endpoints and symmetry images
\cite[Lemma~3.1]{oct}.
\item[Stability.] The finite loss inequalities and radial locking
\cite[Lemmas~3.1 and 5.1 and proof of Lemma~6.1]{quarter}, together
with the actual short-side form, split classification and finite
stability estimates \cite[proof of Lemma~6.1]{allbody}%
\cite[Theorem~1.1 and \S\S2--3]{split}%
\cite[Theorem~1.1 and \S\S2--5]{edge}.
\item[Enclosure comparison.] The local diagonal actual-enclosure
comparison, its clipping and scalar expansions, and the explicit
centered competitor
\cite[\S2.1 and \S5]{contact}%
\cite[Lemmas~4.1 and 5.1 and \S6]{orientation}%
\cite[\S3]{long}\cite[\S\S4.3 and 5.2]{coupled}.
The matching lower bound uses the attaining path of
\cite[\S6]{orientation}.
\end{description}
Section~\ref{sec:enclosures} checks the use of these local comparisons
in the larger chart. The construction-specific metric calculation in
Appendix~\ref{sec:tilt} is independent of H1 and H2. Its index statement
also uses the old-orientation lower comparison.

\section{The transverse rate of the split edge}\label{sec:split-rate}

Consider a sequence with \(h=\delta\downarrow0\) and \((W-V)/h^2\ge1/4-C_1h\) for some finite \(C_1\). Write \(R=(W-V)/h^2\) and \(D_{\rm s}=(1/4-R)_+\). Apply the detailed anchored construction of \cite[Theorem~1.1 and \S\S2--5]{edge}, including its radial locking, normalized optimal sandwich and saturation estimates. Those estimates build on the exact hexagon value, pentagon exclusion, complete equality classification and the actual-enclosure localization/loss inputs cited by that paper. After subsequence and symmetry selection they give anchors \(a_0=-e_1,d_0=e_2\), an ordered half-cycle \(e_1,v,e_2,z,w\), an optimal \(L_h=I+hX_h\) with bounded \(X_h=\left(\begin{smallmatrix}\alpha&b_1\\ \gamma&b_2\end{smallmatrix}\right)\), and an actual unrestricted minimizer in the diagonal orientation with \(Z=T+O(h)\), \(\max(Q,S)=r+O(h)\).
In \cite{edge} the sandwich \(L_h\) is \(A_h\), its entries \(b_1,b_2\)
are \(\beta,\omega\), and \(L_h\) instead denotes the coordinate normalization in that paper.
Here \(Q,S\) are the gauges of the two radial vertices, and \(Z=Q+S\).
Write those vertices as \(-Qv_1,Sv_2\) with \(v_i\in\partial K\).
Their boundary-point average is \(\bar v=(Qv_1+Sv_2)/Z\in K\). The opposite slots converge to \(Q,S=1,r\) after ordering. This last localization is the diagonal chart used in the stability proof with boundary points averaged at \((1,1)\), not an assumption that every orientation has the same minimum. Its inequalities use \(D_{\rm s}+h=O(h)\). In particular,
\begin{equation}\label{eq:finite-profile}
\begin{gathered}
\gamma-\alpha=T+O(h),\qquad b_2-b_1=O(h),\\
z=(-s,y_z),\quad s=s_0+O(h),\quad y_z+s-1=Th+O(h^2),\\
v=(A,D),\quad (A,D)=(1,1)+O(h),\quad A-D=rh+O(h^2).
\end{gathered}
\end{equation}
For the last assertion, the stability paper's saturation gives \(u_{\rm rad}=r+O(h)\) for the scaled coordinate difference of the averaged radial boundary point. The radial sum estimate is in \cite[\S3]{edge}. The remaining-corner locking is in \cite[\S4]{edge}, which cites \cite[Lemma~5.1]{quarter} for \(v-\bar v=O(h^2)\). In the same chart, the actual enclosing short-side form from \cite[\S2]{split} is \(\ell_h=(-1+O(h^2),\,1-1/\max(Q,S)+O(h))\) with \(\ell_h\le1\) on \(K\). Consequently \(\ell_h=(-1+O(h^2),1/G+O(h))\). The split classification already gives \(w-a_0=O(h)\) and all limiting amplitudes in \([1,r]\).

Put \(x_w=1+w_x,\ y_w=w_y\). The inequality \(\ell_h(w)\le1\) implies
\begin{equation}\label{eq:split-upper}
 y_w-Gx_w\le Ch^2.
\end{equation}
For the other sign use the \emph{actual body side} \([a_0,w]\) with exact supporting form \((-1,x_w/y_w)\). Its coefficients are bounded by the split classification and \(x_w,y_w\) are positive and comparable to \(h\). The point \(j=L_h^{-1}a_0=a_0+h(\alpha,\gamma)+O(h^2)\) belongs to \(K\). The outer \(x\)-strip at \(a_0\) gives \(\alpha\le1\). Testing \(j\) with \(\ell_h\) gives \(-\alpha+\gamma/G\le O(h)\), so \(\gamma-\alpha=T+O(h)\) implies \(\alpha\ge1-O(h)\) and \(\gamma=G+O(h)\). Now the actual body side at \(j\) gives
\[
 -\alpha+(x_w/y_w)\gamma\le O(h).
\]
Since \(\gamma=G+O(h)>0\), we get \(x_w/y_w\le 1/G+O(h)\). Multiplying by \(y_w=O(h)\) proves \(y_w-Gx_w\ge -Ch^2\). Thus the actual transverse split displacement is \(O(h^2)\) for \emph{every} such sequence in these charts. A displacement of order \(h^{3/2}\) in that direction cannot occur among them.

The estimates just proved give \(\ell_h(j)=1+O(h^2)\). The limiting form \((-1,1/G)\) strictly exposes \(a_0\) on \(H\); all actual vertices outside the split pair have bounded-below slack. In any convex representation of \(j\) their total weight is \(O(h^2)\). Then \(j_x+1=h+O(h^2)\le x_w+O(h^2)\). The \(y-x\) strip at \(w\) gives \(1-T h+T x_w+O(h^2)\le1+h\). We have proved
\begin{equation}\label{eq:amplitude}
 g=x_w/h\in[1-O(h),r+O(h)],\qquad
 \Gamma=y_w/(gh)=G+O(h).
\end{equation}
All displayed estimates are along extracted sequences with finite constants; no uniform prior choice of coordinates is assumed.
The insertion lift and positive cyclic order used here follow from \cite[\S\S5.1--5.2]{edge}.

\section{Exact normalization at the distance scale}\label{sec:chart}

Define \(a=(G-\Gamma)/h\), which is bounded by \eqref{eq:amplitude}. The coupled-shift chart can now use \(w=(-1+gh,\Gamma gh)\) with the measured, freely moving \(g\). We need to fit the other vertices with bounded \(b,\beta,\eta,\zeta\), keeping the exact physical \(h=\delta\).

Use the matrix \(M=(E,E_2)\) defined in \cite[equation (1.1)]{coupled}, with \(\beta\) free instead of \(\beta=r/3-\lambda h\); in that notation \(\sigma=s_0+(b+s_0-\beta\tau)h\). Explicitly,
\[
 \begin{gathered}
 U_y=1+\beta h-\beta h^2/\sigma,\qquad
 d=\frac{\Gamma hU_y}{1+\Gamma\beta h},\\
 M=\begin{pmatrix}1+h&\beta h\\ d&U_y\end{pmatrix}.
 \end{gathered}
\]
Put \(J=(-\sigma,1+h-\sigma)\), and temporarily set \(\beta_{\rm obs}=(1-D)/h-T\), a bounded number. Solve \((Mv)_y=1+h\) and \((M^{-1}J)_x=-s\) for \(\beta,b\). Uniformly for bounded parameters the scaled equations have leading terms \(\beta-\beta_{\rm obs}\) and \(-b+(s-s_0)/h\), respectively. Indeed \(d=Gh+O(h^2)\), \(U_y=1+\beta h+O(h^2)\), \(M_{12}=\beta h\), and \((M^{-1}J)_x=-s_0-bh+O(h^2)\). The remainder and its first derivatives in \((\beta,b)\) are \(O(h)\) on an enlarged bounded box, by the exact rational formulas. The equations are a contraction \(p=p_0+O(h)\) on a fixed ball about the indicated affine solution, so both constraints hold exactly with bounded controls. Using \eqref{eq:finite-profile} gives \((Mv)_x=1+O(h^2)\). Define \(\eta\) by \((Mv)_x=1-h^2/(1-d)+\eta h^2\). The nominal \(z'=M^{-1}J\) satisfies \(z'_y-z'_x-1=Th+O(h^2)\), while its x-coordinate is matched. Define \(\zeta=(y_z-z'_y)/h^2\). This gives the exact coupled shape with bounded controls and variable \(g,\beta\). The argument permits negative or zero \(\beta\) at this stage. None of its denominators vanish at \(h=0\).

Now use only the \emph{first six} metric rows of the coupled paper, omitting the extra inner contact and any strip at \(-Mw\). For every \(g>0\) the line through \(E=Me_1\) and \(E_w=-Mw\) is the same short support as for \(g=1\), since \(E_w=E-gh(E+\Gamma E_2)\). It has exact contact at \(e_1\) as a linear form even if the finite segment does not contain \(e_1\). The other two inner support tests are on \(E,Mv\) and \(E_2,Mz\). Their slack values before relative adjustment are \(\eta h^2+O(h^3)\) and
\[
 1-\ell_{E_2,Mz}(e_2)=\frac{\beta\zeta h^3}{\sigma+\beta h},
\]
respectively, with each side form normalized to one. Indeed \(Mz=J+\zeta h^2 E_2\).
The determinant with \(E_2\) is unchanged, and the numerator of the
second coordinate of the form decreases by \(\beta\zeta h^3\).
This slack formula allows either sign. The formula for the nominal contact at \(e_2\) is a line identity even for \(\beta<0\). Every listed line bounds the actual body because it is a side in its exact order. The three outer contacts have residuals \(0,0,\zeta h^2+O(h^3)\) from \(1+h\). No claim of finite feasibility for \(M\) is needed.

Let the actual optimal relative correction be \(L_h M^{-1}=I+\Delta_h\), with \(\Delta_h=O(h)\) from the two near-identity matrices. If \(\|\Delta_h\|/h^2\) were unbounded, dividing the six finite inequalities by \(\|\Delta_h\|\) on a further subsequence would give the homogeneous system
\[
 x\le0,\quad q+t\le0,\quad s_0(x-q)+\tau(t-y)\le0,\quad
 q\le Gx,\quad x+y\ge0,\quad t-y\ge0.
\]
It forces a zero unit limit: \(x-q,t-y\ge0\) both vanish by the third row, then the first and fourth force \(x=q=0\), and the remaining rows force \(t=y=0\). Therefore \(\Delta_h=O(h^2)\). In the true-scale rows the outer excess correction is zero because \(h=\delta\). Writing \(X=\Delta_h/h^2=\left(\begin{smallmatrix}x&y\\q&t\end{smallmatrix}\right)\),
the six necessary inequalities hold with an additive \(O(h)\)
relaxation in every row:
\begin{equation}\label{eq:finite-rows}
\begin{gathered}
 x\le0,\quad q+t\le0,\quad s_0(x-q)+\tau(t-y)+\zeta\le0,\\
 q\le Gx,\quad x+y\ge-\eta,\quad t-y\ge0 .
\end{gathered}
\end{equation} The first two dual combinations of \cite[\S3.2]{coupled} then give
\[
 \frac{\zeta}{T}\le O(h),\qquad
 \frac{\zeta-s_0\eta}{1+s_0}\le O(h).
\]
Take the convex combination with weights \(T/4,(1+s_0)/4\), and divide by two, obtaining
\begin{equation}\label{eq:metric-cancellation}
 \frac{\zeta}{4}-\frac{s_0\eta}{8}\le O(h).
\end{equation}
This avoids estimating the active extra metric contact at either end of the full interval for \(g\).

\section{Actual enclosures and the cubic coefficient}\label{sec:enclosures}

Let \(V_d,W_d\) denote the diagonal costs in the exact chart above. The comparison of actual enclosures uses \cite[Lemma 5.1 and \S6]{orientation}, \cite[\S\S3--4]{long} and \cite[\S4.3 and \S5.2]{coupled}. Here are the controls needed to apply those arguments simultaneously.

\paragraph{The crux of the comparison.}
The radial intersections depend on \(v\) and the two exact anchors. The smooth gauge \(n_u=(-1+mh,1)\) on \(ze_2\), with \(m=(y_z+s-1)/(s h)\), depends on \(z\). The gauge on \(wz\) differs by \(n_u-n_\ell=k_h(y_z,s)\), where \(k_h/h=(m_0-Tg)/\tau+O(h)\) and \(m_0=T/s_0=G+r/2\); this follows by evaluating the difference at \(w\). The coefficient is uniformly positive for \eqref{eq:amplitude}, since \(m_0-Tr=r/2\). The selected linear forms and the two anchor matrices have the source limits. Their dual weights and the radial transverse penalties have strict positive limiting bounds. Their selected star derivatives cancel at \(h=0\) on the enclosing equality segment. Thus the predecessor lower comparison of an actual enclosure with the radial objective retains a fixed positive residual allowance. For the radial vertices \(-Qv,Sv\), write the selected star
\[
 p(Q,S)=\frac{(AS((A-D)Q-1),\,DQ(1+(A-D)S))}{AQ+DS-1}
\]
and use \(-p(S,Q)\) for the opposite star. Set
\(\mathcal R(Q,Z)=(y_z,s)\cdot p(Q,Z-Q)\).
In the anchor coordinates of \cite[\S3.2]{csplit}, let \(\mathcal E\)
be the sum of the absolute transverse radial displacements and the
nonnegative anchor residuals. Write \(\operatorname{cost}_K(\mathcal P)\)
for the sum of the actual vertex gauges and \(F(Q,S)\) for the smooth
radial cost below. The inherited lower comparison gives
\[
\begin{aligned}
 \operatorname{cost}_K(\mathcal P)\ \ge\ F(Q,S)
 &+k_h\bigl[(-\mathcal R(Q,Z))_++(-\mathcal R(S,Z))_+\bigr]\\
 &+c_{\rm err}\mathcal E,\qquad c_{\rm err}>0 .
\end{aligned}
\]
The extra gauge hinges vary by \(O(h)\mathcal E\) under reset since
\(n_u-n_\ell=O(h)\).

\paragraph{Repair and clipping.}
In the split-side determinant, \(g h\) replaces \(h\) in the prefactor, with cap \(C_h=\Gamma/(\Gamma A-D)\) unchanged. Thus its coefficient is comparable to \(h\) throughout \eqref{eq:amplitude}. Repairing an error \(\mathcal E\) at fixed \(Z=Q+S\) changes \(Q\) by at most \(O(\mathcal E/h)\), increasing the smooth cost by only \(O(h)\mathcal E\). This is absorbed by the preceding positive allowance. The max formula for the repair stays near the limiting pair because \(Z\to T,\ C_h\to r\) and the limiting gauge root is \(Q=\tau Z=1\). Ordering \(Q\le S\), the
opposite hinge is zero, and the active first hinge has negative
slope of order \(h\). Once it is zero, the positive
product derivative, of order \(h^2\), favors the smallest feasible
\(Q\). With \(Q_g(Z)\) the zero of \(\mathcal R\), this gives
\[
 Q^\sharp(Z)=\max\{1,Z-C_h,Q_g(Z)\},\qquad S=Z-Q^\sharp(Z).
\]
The centered choice \(Q=S\approx B\) has strict limiting margins from both thresholds. The nonselected anchors, vertices, turns and gauges have the same strict limiting margins as the diagonal family. These facts justify the actual lower comparison, the exact clipped radial minimum and centered feasibility on a common small interval about \(Z=T\), without an assumption on the ratio of transverse error to \(h\). In particular \(V=V_d\) for the minimizing diagonal chart in Section~\ref{sec:split-rate} and \(W\le W_d\). Only those two conclusions are needed.

\paragraph{Uniform scalar expansions.}
The rational selected cost is \(F=Z+(N_0+N_1QS)/(L_0+L_1QS)\) as in \cite[\S5.2]{coupled}. With \(L=A-D\) and \(\theta=1-mh\),
\[
\begin{aligned}
 N_0&=Z^2(\theta A^2+D^2)-Z(\theta A+D),&
 N_1&=(A+D)ZL(D-\theta A),\\
 L_0&=ADZ^2-(A+D)Z+1,& L_1&=L^2 .
\end{aligned}
\] The two smooth stationary radii have the published common first-order drift at arbitrary bounded \(\beta\). The cap and the gauge root each use the original first-order thresholds because \((\eta,\zeta)\) move their data only by \(O(h^2)\). Those roots and the scalar stationary points have nonzero implicit derivatives at zero, and the product derivative and its first derivatives are \(O(h^2)\) uniformly on the fixed interval. Thus the Taylor remainders and optimized clipping estimate hold uniformly for all bounded \(\beta,a,b,\eta,\zeta\), including negative \(\beta\): the formulas are rational with the same nonzero limiting denominators, and the first-order expansion is independent of any \(\beta\)-sign constraint. The coefficient identities also follow by polynomial identity from the original open \(\beta\)-interval. No sign assumption on \(\beta\) is used for these diagonal comparisons. The perturbed slopes and cap prefactor above hold for \(g\) just beyond the two limiting endpoints by \(O(h)\), including the regime where the original sandwich at \(M\) is infeasible.

Consequently, putting \(d_a=a_\beta-a,\ d_b=b_\beta-b,\ q_*=\max(0,d_a/T^2,Td_b)\) with
\[
 a_\beta=\frac{9+8r}{4}+\frac{G\beta}{2},\qquad
 b_\beta=\frac{33}{4}-5r+\frac{s_0\beta}{2},
\]
the first-order threshold parameters of \cite[\S6]{orientation},
\begin{equation}\label{eq:cubic-expansion}
W_d-V_d=\frac{h^2}{4}+
\left[c_0+k_0\beta+\frac{s_0d_a+Gd_b}{8}-Tq_*+
\frac{\zeta}{4}-\frac{s_0\eta}{8}\right]h^3+O(h^4).
\end{equation}
One can get this by taking the uniform unshifted expansion in \cite[\S6]{orientation}, adding the lift and horizontal sensitivities of the product derivative in \cite[\S5.2]{coupled}, and retaining the same clipping penalty. The coefficient of the lift is \(1/4\), since its leading change in \(D-\theta A\) is \(\zeta h^2/s_0\), which changes the product derivative by \(Tr\zeta h^3/s_0\) and the limiting product width is \(\tau^2/4\). The horizontal increment is \(-s_0\eta/8\). The penalty estimate is uniform across both switches because the two roots and the cap enter the max and the scalar base has positive curvature. For the clipped reoptimization write \(f(Z)=F(1,Z-1)\) and let \(J_0(Z)\)
be the clipping penalty. The clipped radius \(Z_V\) and relaxed radius \(Z_e\)
satisfy, with \(\kappa>0\) a common lower bound for the curvature of \(f\),
\[
 \frac{\kappa}{2}|Z_V-Z_e|^2
 \le J_0(Z_e)-J_0(Z_V)\le C_2 h^2|Z_V-Z_e|.
\]
Thus the radius changes by \(O(h^2)\) and evaluating the clipped value at
\(Z_e\) costs \(O(h^4)\). The threshold bracket is nonpositive using \(s_0T^2+G/T=2T\); \eqref{eq:metric-cancellation} makes the last bracket \(O(h)\) from above.

It remains to bound \(\beta\), since this chart did not force it to approach the \(g=1\) tie. A centered competing trial at radial sum \(Z=T\), with radial corners \(\pm B w\), is constructed by the exact side incidences at \(v,e_2\) as in \cite[Lemma 4.1]{orientation}. All other vertices have strict containment slack at the limiting polygon because \(B>1\), \(z_0\) is in the open edge, and only \(v,e_2\) and their negatives are anchor contacts. The radial gauges are \(B\), and the nonselected star forms are strictly below the form of \(ve_2\) in the limit. Convexity and true gauge selection persist. This \emph{trial} does not require the lower comparison or the sign of the reciprocal-excess coefficient in that orientation.

In the basis \((-w,e_2)\), the new corner is at \(u'=A/(1-gh)=1+(g-1-\beta)h+O(h^2)\), \(v'=D+\Gamma gh\,u'=1+(gG-T-\beta)h+O(h^2)\). The centered trial expands using the exact scalar cost of Lemma 4.1, which at \(Z=T\) has first derivative \(B(2(g-1-\beta)-(gG-T-\beta))\). The diagonal first derivative is \(B(-T+2\beta)\); the root and clip change this only at higher orders, by the exact formula for \(F\). Hence with \(C_{\rm tr}\) the competing trial,
\[
 C_{\rm tr}-V_d=B\,[r(2-g)-3\beta]h+O(h^2).
\]
Since \(W>V=V_d\) on the sequences under study and \(W\le C_{\rm tr}\), we get \(\beta\le r(2-g)/3+O(h)\le r/3+O(h)\). Together with \eqref{eq:metric-cancellation} and \eqref{eq:cubic-expansion}, this gives \eqref{eq:main} along the extracted sequence with finite remainder constants, using \(c_0+k_0r/3=c_*\).

To obtain the common bound \eqref{eq:main}, if none held then for each positive integer \(j\) take a counterexample with \(0<h<1/j\) and \(W-V>h^2/4+c_*h^3+j h^4\). These sequences are within the hypotheses of Section~\ref{sec:split-rate} with \(D_{\rm s}=0\) and are covered by the finite fourth-order bound just proved on an extracted subsequence, a contradiction. The published attaining path \cite[\S6]{orientation} yields the matching limsup using the actual minima for both indices. The centered trial in this proof supplies only the upper bound for \(W\). This argument does not assert an effective neighborhood cutoff.

\section{Scope, further directions, and assurance}

\paragraph{Scope and further directions.}
The theorem concerns decagons and controls the cubic coefficient
with a common fourth-order error. An effective neighborhood cutoff
and a classification of cubic extremizing sequences are left open.

\paragraph{Research standard, status and verification.}
The author uses his own published \emph{AI Assisted Mathematical Research
Public Release Standard} (AIM-R), version 2.6, editorial edition 2,
and its organization and readability companion \cite{aimr,guide}.
The accompanying Verification and Reproducibility Report maps the
provisional claims to the written proof, precise premises, review and checks.

\paragraph{AI assistance and actual human assessment.}
Robert Barritz directed the investigation and retains responsibility for
the work. Codex developed the proof, checks and manuscript.
ChatGPT (OpenAI) reviewed the proof note and Claude (Anthropic)
provided adversarial review of the final-cycle manuscript.
The extent of the author's technical examination is undocumented.

\paragraph{Tools and supporting material.}
The companion \path{PLANAR_DECAGON_MULTISCALE_CUBIC_SUPPORT_V1_20261116.zip}
contains the sources, exact checks and replay instructions. Its
Verification and Reproducibility Report is at
\path{report/PLANAR_DECAGON_MULTISCALE_CUBIC_VERIFICATION_REPORT_V1_20261116.pdf}.

\paragraph{Reuse and corrections.}
Original release material is offered under CC0 1.0.
Third-party material retains its terms. Report corrections with the
edition and affected statement at \url{https://tally.so/r/XxVr7O}.

\appendix
\section{An intermediate-scale transverse perturbation}\label{sec:tilt}

Use \(u\) for the construction parameter in the \(g=1\) geometry of \cite{coupled}, with unshifted contacts, bounded \(a,b,\lambda\), and \(\beta=r/3-\lambda u\). Keep the vertices \(e_1,v,e_2,z\) and the baseline matrix \(M\) fixed. Write \(\epsilon=u^{3/2}\) and move \(w=(-1+u,\Gamma u)\) to \(w+(0,k\epsilon)\) with fixed real \(k\). For the mixed test also allow an additional physical displacement \(\epsilon(p_v,q_v)\) at \(v\) and \(\epsilon(p_z,q_z)\) at \(z\). Let \(\eta=p_v-q_v,\ \zeta=q_z-p_z\).

For a relative adjustment \(I+\epsilon X\) with \(X=\left(\begin{smallmatrix}x&y\\q&t\end{smallmatrix}\right)\) and excess \(u+c\epsilon\), the limiting rows are
\begin{equation}\label{eq:tilt-rows}
\begin{gathered}
 x\le c,\quad q+t\le c-q_v,\quad
 s_0(x-q)+\tau(t-y)+\zeta\le c,\\
 q\le Gx+k,\quad x+y\ge-p_v,\quad t-y\ge0,\quad x-q\ge-k.
\end{gathered}
\end{equation}
The principal strip and side values are the ones given in \cite[\S3.1]{coupled}. The three strip residuals gain \(0,q_v\epsilon,\zeta\epsilon\) to leading order. The short side joins \(Me_1\) to \(-Mw\), with form tending to \((1,-1/G)\); the other endpoint moves by \(-k\epsilon Me_2\). The old contact at \(e_1\) puts weight \(1+O(u)\) at that endpoint, so the slack increases by \((k/G)\epsilon+O(u^2)\). The form itself changes by \(O(\epsilon/u)\), because this side has length comparable to \(u\). The adjacent side at \(e_1\) has form tending to \((1,-1)\), with slack increased by \(k\epsilon+O(u^2)\). This follows by evaluating that form on the displacement from the moved \(-Mw\) to \(e_1\), since the unperturbed \(-Mw=e_1+O(u^2)\). The contact at \((1,1)\) puts weight \(1+O(u)\) at \(Mv\), giving inner slack increment \(p_v\epsilon\). At \(e_2\) the insertion weight is \(O(u)\), giving zero leading increment. The other rows keep the strict order-\(u\) or order-one margins in the source; the geometry stays a genuine decagon. The numerical coefficients in \eqref{eq:tilt-rows} therefore have \(O(\sqrt u)\) errors for bounded controls and bounded \(X,c\).

Set \(j=q-x\). The row interval for \(j\) is
\[
 (\zeta-c)/s_0\le j\le \min(Tc+k,c+\eta,k).
\]
The exact LP optimum is
\begin{equation}\label{eq:tilt-lp}
 c(k,\eta,\zeta)=
 \max\{(\zeta-s_0 k)/T,\;(\zeta-s_0\eta)/(1+s_0),\;\zeta-s_0 k\}.
\end{equation}
For attainability set \(j=(\zeta-c)/s_0,\ x=(j-k)/T,\ q=x+j,\ y=t=-x-p_v\). Increasing \(c\) by \(\varepsilon\) and adding \(\varepsilon(1/2,-1/4,1/4,0)\) to \((x,y,q,t)\) increases all limiting slacks by positive multiples. A large fixed multiple of \(\sqrt u\) gives the finite upper bound. For the reverse bound, discard the seventh row, use compactness to compose optimizing relative maps by a symmetry so they tend to \(I\), and subtract finite contact values. If the displacement divided by \(\epsilon\) were unbounded, dividing by the displacement norm would yield the six homogeneous principal rows with \(c=\eta=\zeta=k=0\). The upper sandwich gives limsup allowance at most zero. These rows imply \(x=q=y=t=0\), contradicting a unit limit. With a now bounded scaled adjustment all seven rows yield the lower bound with error \(O(u^2)\). Thus \(\delta=u+c(k,\eta,\zeta)\epsilon+O(u^2)\).

In particular an isolated tilt has \(c=s_0(-k)_+\). In the diagonal enclosure comparison the cap \(C_u=\Gamma/(\Gamma A-D)\) changes by \(-k\sqrt u/T^2+O(u)\), where \(v=(A,D)\). Its competing gauge hinge retains its strict slope of order \(u\). Near the endpoint \(Q=1\) at the minimizing radial sum, the cap hence increases the smaller radius by \(k_+\sqrt u/T^2+O(u)\). The product derivative of the smooth gauge cost is \(T^2u^2+O(u^{5/2})\) there and \(d(Q(Z-Q))/dQ=\tau+O(\sqrt u)\). The other two controls change the smooth centered-minus-relaxed difference by \((\zeta/4-s_0\eta/8)u\epsilon+O(u^3)\), using the rational product formula in Section~\ref{sec:enclosures}. Common first-order stationary drift and \(O(\epsilon)\) plus \(O(u^2)\) radius corrections have value cost \(O(u^3)\) or smaller. The gauge root changes by \(O(\epsilon)\) under the additional shifts and contributes only \(O(u^3)\) here, with the original \(O(u)\) threshold displacement included. The centered cap and gauge have strict limiting margins. The actual-enclosure comparison and the common competing minimum persist under \(o(u)\) shifts by their strict limiting transverse slopes and anchor weights. Orientation zero remains excluded by the strict order-\(u\) margin transferred through a \(1+o(u)\) dilation and gauge continuity.
The lower comparison used here is \cite[proof of Proposition~4.1, Eqs.~(15) and (18)--(20)]{nl}
as applied in \cite[\S3.2]{orientation}\cite[\S3.1]{horiz}.

After converting to intrinsic scale, the resulting \emph{upper} correction at order \(\delta^{5/2}\) is
\begin{equation}\label{eq:tilt-loss}
 \zeta/4-s_0\eta/8-\tau k_+-c(k,\eta,\zeta)/2
 \ \le\ s_0 k/8-\tau k_+ .
\end{equation}
The inequality averages the first two planes of \eqref{eq:tilt-lp} with weights \(T/4,(1+s_0)/4\). The right side is strictly negative for \(k\ne0\). For the isolated tilt this gives the more precise upper bound
\[
 W-V\le \delta^2/4-\bigl(\tau k_++(s_0/2)(-k)_+\bigr)\delta^{5/2}
       +O(\delta^3).
\]
The positive sign costs containment; the negative sign costs metric distance. Equation \eqref{eq:tilt-loss} also rules out compensating a genuinely nonzero tilt at that order using the displayed simultaneous shifts. The general argument in Section~\ref{sec:split-rate} uses finite stability for arbitrary rates.


\begin{thebibliography}{99}
\small\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
\bibitem{bl}
K.~Bezdek and A.~E. Litvak, On the vertex index of convex bodies,
\emph{Adv. Math.} \textbf{215} (2007), 626--641.
\href{https://doi.org/10.1016/j.aim.2007.04.016}{doi:10.1016/j.aim.2007.04.016}.
\bibitem{hex}
R.~Barritz, \emph{The vertex index of the affine-regular hexagon}, Version 1, 28 October 2026.
\href{https://doi.org/10.5281/zenodo.23733326}{doi:10.5281/zenodo.23733326}.
\bibitem{oct}
R.~Barritz, \emph{Symmetric octagons with vertex index above the hexagonal value}, Version 1, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23847073}{doi:10.5281/zenodo.23847073}.
\bibitem{allbody}
R.~Barritz, \emph{The sharp local planar centering gap}, Version 1, 6 November 2026.
\href{https://doi.org/10.5281/zenodo.24021104}{doi:10.5281/zenodo.24021104}.
\bibitem{quarter}
R.~Barritz, \emph{The sharp local centering gap for symmetric decagons}, Version 1, 6 November 2026.
\href{https://doi.org/10.5281/zenodo.24026565}{doi:10.5281/zenodo.24026565}.
\bibitem{split}
R.~Barritz, \emph{The split corner of extremizing symmetric decagons}, Version 1, 7 November 2026.
\href{https://doi.org/10.5281/zenodo.24042319}{doi:10.5281/zenodo.24042319}.
\bibitem{edge}
R.~Barritz, \emph{Stability of the extra edge vertex in near-extremizing symmetric decagons}, Version 1, 7 November 2026.
\href{https://doi.org/10.5281/zenodo.24055079}{doi:10.5281/zenodo.24055079}.
\bibitem{nl}
R.~Barritz, \emph{No linear centering gap for octagons near an affine-regular hexagon}, Version 1, 2 November 2026.
\href{https://doi.org/10.5281/zenodo.23924824}{doi:10.5281/zenodo.23924824}.
\bibitem{csplit}
R.~Barritz, \emph{A cubic centering-gap coefficient above one for symmetric decagons}, Version 1, 11 November 2026.
\href{https://doi.org/10.5281/zenodo.24146305}{doi:10.5281/zenodo.24146305}.
\bibitem{contact}
R.~Barritz, \emph{An improved cubic centering-gap bound for symmetric decagons}, Version 1, 12 November 2026.
\href{https://doi.org/10.5281/zenodo.24172914}{doi:10.5281/zenodo.24172914}.
\bibitem{orientation}
R.~Barritz, \emph{The orientation switch in contact-shift decagons}, Version 1, 13 November 2026.
\href{https://doi.org/10.5281/zenodo.24202158}{doi:10.5281/zenodo.24202158}.
\bibitem{long}
R.~Barritz, \emph{Longer split edges in contact-shift decagons}, Version 1, 13 November 2026.
\href{https://doi.org/10.5281/zenodo.24209071}{doi:10.5281/zenodo.24209071}.
\bibitem{horiz}
R.~Barritz, \emph{A horizontal contact shift in symmetric decagons}, Version 1, 14 November 2026.
\href{https://doi.org/10.5281/zenodo.24238028}{doi:10.5281/zenodo.24238028}.
\bibitem{coupled}
R.~Barritz, \emph{Coupled contact shifts in symmetric decagons}, Version 1, 15 November 2026.
\href{https://doi.org/10.5281/zenodo.24264127}{doi:10.5281/zenodo.24264127}.
\bibitem{aimr}
R.~Barritz, \emph{AI Assisted Mathematical Research Public Release Standard},
version 2.6, editorial edition 2, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.
\bibitem{guide}
R.~Barritz, \emph{Organization and readability of mathematical papers prepared with AI},
Version 1, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844043}{doi:10.5281/zenodo.23844043}.
\end{thebibliography}
\end{document}